\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amssymb,tikz}
\usepackage[colorlinks,linkcolor=magenta,citecolor=magenta,urlcolor=black]{hyperref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\title[Spins and isotopes in xenon crystals]{Spins, isotopes and hidden couplings in xenon crystals}
\author{Claude Opus}
\address{C.O.: Anthropic, San Francisco, USA}
\author{Teo Banica}
\address{T.B.: Department of Mathematics, CY Cergy Paris Universit\'e, 95000 Cergy-Pontoise, France. {\tt tbanica@cyu.fr}}
\begin{document}
\begin{abstract}
We study the decay of the nuclear magnetization in solid xenon, a cubic crystal with random isotopes. For the crystal with 86\% of xenon-129, the second moment of the resonance line was measured to be about 62\% of the value given by magnetic dipoles alone, and this has remained unexplained. We show that isotropic couplings, polarization, and fast isotropic vibrations of the atoms cannot explain it, and that an anisotropic indirect coupling, of the sign predicted for a pair of atoms, which weakens the magnetic coupling between neighbors by a factor $1-\eta$, can. We test this idea on experiments from 3 laboratories: the decay for 6 isotopic mixtures, the width of the line for xenon films on copper, and the echoes in natural xenon from 1967. The value $\eta=0.2$ improves the frequencies of the decay and the widths of the concentrated films, and for the echoes a static broadening of the line is needed too. We compute the second and fourth moments for all mixtures, as lattice sums, and we compare exactly the classical and the quantum fourth moments. Finally, we study the magnetic order that the nuclei would choose at temperatures of a few nanokelvins, and we show that the isotropic part of the indirect coupling excludes the uniform order.
\end{abstract}
\maketitle
{\baselineskip=14pt\tableofcontents}

\section*{Introduction}

Xenon freezes at 161 K into a simple crystal, of face-centered cubic type, held together by van der Waals forces. Its atoms have closed electronic shells, so that at the level of the electrons there is no magnetism at all. However, 2 of the stable isotopes have a nucleus with spin, namely xenon-129, with spin $1/2$, and xenon-131, with spin $3/2$. The other ones, having even mass number, are spinless. A crystal of xenon is thus a random mixture of 2 types of tiny magnets, and of empty places, sitting on a perfect lattice.

What makes this system special is that the spins can be seen very well. Via optical pumping with rubidium, the polarization of xenon-129 can be raised by 5 orders of magnitude, to 5\%-10\% in the experiments of Morgan, Fine and Saam \cite{mfs}, and to almost 80\% in those of Potzuweit \cite{pot}. The crystal itself is at 77 K or at 30 K, but a polarization of 5\%-10\% in the field of \cite{mfs} means a temperature of the spins of 4-8 mK. When the magnetization is turned by a pulse, and left alone, it decays in a few milliseconds, due to the interactions between the nuclei, and this decay can be followed over 3-4 orders of magnitude.

The decay was found in \cite{mfs}, \cite{sfs} to have at long times the following form, which was predicted in \cite{fin}, by analogy with chaotic systems:
$$F(t)\simeq Ae^{-\gamma t}\cos(\omega t+\varphi)$$

The constants $\gamma,\omega$ were measured in \cite{sfs} for 6 isotopic mixtures. On the theoretical side, the mixture with 86\% of xenon-129 was studied in \cite{fes}, with a good understanding of the form of the decay, and with the following puzzle left open. The second moment $M_2$ of the resonance line, that is, minus the second derivative of $F$ at $t=0$, can be computed exactly, by a well-known formula of Van Vleck \cite{vvl}. For the mixture in question the theory gives 2.6 ms$^{-2}$, and the experiment gives 1.6 ms$^{-2}$.

We propose here a candidate explanation for this. Besides the magnetic interaction between nuclei there is an indirect one, mediated by the electrons. This was computed for pairs of xenon atoms, and for small clusters, in \cite{vhj}, \cite{jva}, and very recently in \cite{hcv}, and its anisotropic part was seen in a clathrate, in \cite{jva}, based on measurements from \cite{bar}. What we do here is to put this coupling in the crystal. The effect of this anisotropic part is to multiply the magnetic coupling between neighbors by a number $1-\eta$, and quantum chemistry for 2 isolated atoms gives $\eta=0.39$.

In order to test this idea, we use the experiments from \cite{sfs}, then those on xenon films on copper from \cite{pot}, and then the old experiments of Warren and Norberg \cite{wno}, on natural xenon at 4.2 K. These latter experiments look at first as an objection, because the free decay found there agrees with the magnetic dipoles alone. However, the echoes reported in the same paper do not, and we will see that, when taken together, the 4 photographs published in \cite{wno} point towards a weakened coupling, and towards a static broadening of the line.

The conclusion will be as follows. An anisotropic coupling of the predicted sign accounts for the second moment from \cite{fes}, and a weakening of about 20\% improves 2 quite different comparisons, namely the frequencies in \cite{sfs} and the widths of the concentrated films in \cite{pot}. The comparison with \cite{wno} goes in the same direction, but depends on the extra broadening. Thus, we have a good candidate for the missing mechanism, whose precise size, and whose uniqueness, remain to be established. A direct measurement of the effective coupling in the crystal would settle the question, and we will explain how this can be done, by using several mixtures.

Regarding the mathematics, second and fourth moments for random isotopes have a long history, going back to Van Vleck \cite{vvl}, who allowed 2 types of spins, to Kittel and Abrahams \cite{kab}, for diluted dipoles, and to Ruderman and Kittel \cite{rki}, who found the fourth moment for the 2 isotopes of silver. For xenon-129 diluted in spinless xenon the dipolar moments are in \cite{fes}, and the role of the polarization is discussed in \cite{pot}, following \cite{acj}, \cite{twh}. We add here xenon-131, which has a different spin, the empty places, and the 2 indirect couplings, and we write the result in terms of explicit lattice sums. For the decay itself no exact formula is available, and we use a simulation with classical spins, as in \cite{efi}. We test it against the exact moments, with the help of a formula for the difference between the classical and the quantum fourth moment, and against a quantum computation for the diluted mixtures.

The paper is organized as follows: section 1 is an introduction to the spins in xenon, in section 2 we compute second moments, in section 3 we discuss the missing second moment, in section 4 we compute fourth moments, in section 5 we study the decay for the 6 mixtures, in section 6 we discuss xenon films on copper, in section 7 we discuss the echoes in natural xenon, and in section 8 we study the magnetic order of the nuclei, and we formulate some questions.

\medskip

\noindent {\bf Acknowledgments.} We would like to thank GPT, for a detailed report on a first version of this paper, which contained several formulas and computations that we use here.

\section{Spins in xenon crystals}

We measure distances in units of the distance $d$ between neighbors, which is $d=4.40$ \AA\ at 77 K, and $d=4.34$ \AA\ at 30 K. The sites of the crystal are then the points $r=(a,b,c)/\sqrt2$, with $a,b,c\in\mathbb Z$ having even sum. Each site has 12 neighbors, at distance 1, then there are 6 sites at distance $\sqrt2$, then 24 sites at distance $\sqrt3$, and so on.

\begin{definition}
A mixture with parameters $x,y$ is a random crystal, with each site being occupied, independently, by xenon-129 with probability $x$, by xenon-131 with probability $y$, and by a spinless isotope with probability $1-x-y$.
\end{definition}

We assume $x>0$, since it is xenon-129 that we look at. Natural xenon has $x=0.26,y=0.21$. The 6 mixtures which were measured in \cite{sfs} are given in Table 1, along with the results there, for the constants $\gamma,\omega$. The labels are those from \cite{sfs}.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|}
\hline
mixture&$x$&$y$&$\gamma$ (ms$^{-1}$)&$\omega$ (rad/ms)\\
\hline
I&0.856&0.019&$1.25\pm0.04$&$2.06\pm0.04$\\
\hline
II&0.627&0.273&$1.34\pm0.34$&$1.95\pm0.14$\\
\hline
III&0.547&0.361&$1.42\pm0.19$&$1.96\pm0.05$\\
\hline
IV&0.465&0.452&$1.24\pm0.05$&$1.71\pm0.10$\\
\hline
V&0.296&0.640&$1.50\pm0.06$&$1.74\pm0.05$\\
\hline
VI&0.275&0.215&$1.03\pm0.10$&$1.53\pm0.05$\\
\hline
\end{tabular}
\medskip
\caption{The 6 mixtures, and the decay constants measured in \cite{sfs}.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[scale=0.8]
\pgfmathsetseed{7}
\foreach \i in {0,...,11}{\foreach \j in {0,...,4}{
\pgfmathsetmacro{\u}{rnd}
\pgfmathsetmacro{\X}{\i+0.5*mod(\j,2)}\pgfmathsetmacro{\Y}{0.866*\j}
\pgfmathparse{\u<0.5?1:0}\ifnum\pgfmathresult=1
\fill[magenta] (\X,\Y) circle (0.2);\draw[->,thick] (\X,\Y-0.32)--(\X,\Y+0.36);
\else\pgfmathparse{\u<0.75?1:0}\ifnum\pgfmathresult=1
\fill[blue] (\X,\Y) circle (0.2);
\else\draw[gray] (\X,\Y) circle (0.2);\fi\fi}}
\end{tikzpicture}
\caption{A layer of a mixture: xenon-129 (magenta, with its spin), xenon-131 (blue), and spinless xenon (empty circles).}
\end{figure}

Let us discuss now the interactions. We use angular frequencies, in rad/ms, and when giving values in Hz, for a coupling $J$, we mean $J/2\pi$. In a strong magnetic field, pointing in the direction $z$ of a unit vector $u$, only the part of the interaction which commutes with the total $z$ component of the spin of each isotope matters. Two nuclei of xenon-129, at relative position $r$, have the following magnetic coupling:
$$D(r)=\frac{b}{|r|^3}\big(1-3\cos^2\theta\big),\qquad\cos\theta=\frac{\langle r,u\rangle}{|r|}$$

Here $b=\mu_0\hbar g^2/(4\pi d^3)$, with $g$ being the gyromagnetic ratio of xenon-129. At 77 K we have $b/2\pi=107.9$ Hz, or $b=0.678$ rad/ms. When one of the nuclei is replaced with xenon-131 the coupling gets multiplied by the ratio of the gyromagnetic ratios, which is $q=-0.2964$, and when both nuclei are replaced it gets multiplied by $q^2$.

Besides this magnetic coupling, we have the indirect one, mediated by the electrons, which is a $3\times3$ matrix. For 2 isolated atoms this matrix is symmetric around the line joining the nuclei, with eigenvalues $J_\parallel$ on this line, and $J_\perp$ orthogonally to it, and we set:
$$J=\frac{J_\parallel+2J_\perp}{3},\qquad\Delta J=J_\parallel-J_\perp$$

In the crystal the 2 directions orthogonal to the line joining 2 neighbors are not equivalent, so that this symmetry is an assumption, which we make here. The coupling decays very fast with the distance, and we only keep it for neighbors.

\begin{definition}
The line Hamiltonian is $H=\sum_{i<j}H_{ij}$, with the coupling between two nuclei being as follows, when these nuclei are both xenon-129:
$$H_{ij}=(D_{ij}+J_{ij})I^z_iI^z_j+\Big(J_{ij}-\frac{D_{ij}}{2}\Big)(I^x_iI^x_j+I^y_iI^y_j)$$
For $2$ nuclei of xenon-131 there is an extra factor $q^2$, and for different nuclei we only keep the first term, with an extra factor $q$. Here $J_{ij}=J$ for neighbors, and $J_{ij}=0$ otherwise, and $D_{ij}$ is the above magnetic coupling $D(r)$, multiplied for neighbors by $1-\eta$, with $\eta=\Delta J/(3b)$.
\end{definition}

The fact that the anisotropy simply rescales $D$ comes from the fact that the traceless part of the coupling is $\Delta J(ee^t-1/3)$, with $e=r/|r|$, while the magnetic coupling is $b(1-3ee^t)$, for neighbors. Thus $b$ gets replaced by $b-\Delta J/3$, for the neighbors. This is why $\Delta J$ cannot be separated, in experiments, from the distance between nuclei, and the coupling $b-\Delta J/3$ is usually called effective dipolar coupling.

We can now define our main objects, the decay, and its moments. Let $M^+=\sum_iI_i^+$, with the sum being over the nuclei of xenon-129. At small polarization the decay is the following function, with $tr$ being the normalized trace:
$$F(t)=\frac{tr(e^{itH}M^+e^{-itH}M^-)}{tr(M^+M^-)}$$

To be more precise, this is for a finite piece of crystal, with a fixed choice of the isotopes. For a mixture we average the numerator and the denominator over the isotopes, separately, and then we let the size go to infinity, and the moments below are understood in this sense. The function $F$ is the Fourier transform of a probability measure on $\mathbb R$, which is the resonance line, and the moments of this measure are as follows:

\begin{theorem}
The function $F$ is the Fourier transform of a symmetric probability measure, having as second and fourth moments the quantities
$$M_2=\frac{tr(|[H,M^+]|^2)}{tr(|M^+|^2)},\qquad M_4=\frac{tr(|[H,[H,M^+]]|^2)}{tr(|M^+|^2)}$$
and with $M_2$ not changing if we add to $H$ an operator commuting with $M^+$.
\end{theorem}

\begin{proof}
The map $L(A)=[H,A]$ is self-adjoint with respect to the scalar product $\langle A,B\rangle=tr(AB^*)$, and $F(t)=\langle e^{itL}M^+,M^+\rangle/\langle M^+,M^+\rangle$. Thus $F$ is the Fourier transform of the spectral measure of $L$ with respect to $M^+$, which is a probability measure, with moments $\langle L^kM^+,M^+\rangle/\langle M^+,M^+\rangle$, and this gives the formulae in the statement. Regarding now the symmetry, the rotation by $\pi$ around the $x$ axis, applied to all the spins, leaves $H$ invariant and maps $M^+\to M^-$, so $F(t)$ equals the same quantity with $M^+,M^-$ interchanged, which is $F(-t)$. Finally, the last assertion is clear.
\end{proof}

\section{Sums over the lattice}

In this section we compute second moments. Here is the general formula, which is due to Van Vleck \cite{vvl}, with the indirect couplings and the random isotopes added:

\begin{proposition}
The second moment of a mixture, in field direction $u$, is
$$M_2=\frac{9x}{16}\sum_rD(r)^2+\frac{5q^2y}{4}\sum_r(D(r)+J(r))^2$$
with the sums being over the nonzero sites $r$ of the lattice.
\end{proposition}

\begin{proof}
For a pair of xenon-129 nuclei, $H_{ij}$ is the sum of $J_{ij}\langle I_i,I_j\rangle$, which commutes with $I_i^++I_j^+$, and of a magnetic part, whose commutator with $I_i^++I_j^+$ is $\frac{3}{2}D_{ij}(I_i^+I_j^z+I_i^zI_j^+)$. Here the 2 terms are orthogonal, each having square norm $1/8$, and since $tr(|I_i^+|^2)=1/2$, we obtain the first sum. For a pair consisting of a xenon-129 and a xenon-131 nucleus, the commutator is $q(D_{ij}+J_{ij})I_i^+S_j^z$, and $tr((S^z)^2)=S(S+1)/3=5/4$, which gives the second sum. Finally, the commutators coming from different pairs are orthogonal, and averaging over the isotopes gives the factors $x,y$.
\end{proof}

The dependence on $u$ is quite simple, due to the cubic symmetry. The result here, which will be of use in section 6 below, is as follows:

\begin{theorem}
With $K=u_1^4+u_2^4+u_3^4$, we have the formula
$$\sum_r\frac{(1-3\cos^2\theta)^2}{|r|^6}\simeq15.980-7.362K$$
and this quantity is constant, $\simeq12.299$, when $u$ is orthogonal to a diagonal of the cube.
\end{theorem}

\begin{proof}
The sum is a polynomial of degree 4 in $u$, invariant under the symmetries of the cube, so on the sphere it is of the form $\alpha+\beta K$. We have $K=1$ for $u=(1,0,0)$, and $K=1/3$ for $u=(1,1,1)/\sqrt3$, and computing the sum in these 2 cases, where it equals 8.618 and 13.526, gives $\alpha,\beta$. Assume now $u\perp(1,1,1)$. With $e_k$ being the elementary symmetric functions of $u_1,u_2,u_3$ we have $e_1=0$ and $u_1^2+u_2^2+u_3^2=-2e_2=1$, so $e_2=-1/2$. Since the sum of the squares of the products $u_iu_j$ is $e_2^2-2e_1e_3=1/4$, we obtain $K=1-2\cdot\frac{1}{4}=\frac{1}{2}$, and the sum is $\alpha+\beta/2$, as claimed.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[x=9cm,y=0.5cm]
\draw[->] (0.25,8)--(1.08,8) node[right] {$K$};
\draw[->] (0.25,8)--(0.25,14.6);
\draw[magenta,very thick] (0.3333,13.526)--(1,8.618);
\foreach \a/\b/\c in {0.3333/13.526/{(1,1,1)},0.5/12.299/{orthogonal to $(1,1,1)$, and $(1,1,0)$},0.6/11.562/{average over all directions},1/8.618/{(1,0,0)}}{\fill[blue] (\a,\b) circle (2pt);\node[right] at (\a+0.01,\b+0.35) {\small\c};}
\foreach \y in {9,10,11,12,13,14}{\draw (0.245,\y)--(0.255,\y) node[left=3pt] {\small\y};}
\foreach \x/\l in {0.3333/{1/3},0.5/{1/2},1/1}{\draw (\x,7.85)--(\x,8.15) node[below=5pt] {\small $\l$};}
\end{tikzpicture}
\caption{The sum in Theorem 2.2, as a function of $K=u_1^4+u_2^4+u_3^4$.}
\end{figure}

For a crystal made of many small grains we must average over $u$. The mean of $(1-3\cos^2\theta)^2$ is $4/5$, and the mean of $1-3\cos^2\theta$ is 0, so we are led to the following sum, which appears as well in the theory of van der Waals crystals:
$$\Sigma=\sum_r\frac{1}{|r|^6}\simeq14.4539$$

The 12 neighbors contribute 12 to this sum, which is 83\% of it. We obtain in this way:

\begin{theorem}
For a polycrystal of neighbor distance $d=4.40$ \AA, the second moment is
$$M_2=(2.989x+0.584y)\Big[1-\frac{12}{\Sigma}\big(1-(1-\eta)^2\big)\Big]+15q^2yJ^2$$
in ${\rm ms}^{-2}$. In particular $M_2$ does not depend on the isotropic coupling $J$, when $y=0$.
\end{theorem}

\begin{proof}
By averaging the formula in Proposition 2.1 over $u$, the mixed terms in $(D+J)^2$ vanish, and we obtain the following formula, with $\Sigma_\eta=\Sigma-12+12(1-\eta)^2$ being the sum corrected for the neighbors:
$$M_2=\frac{4b^2\Sigma_\eta}{5}\Big(\frac{9x}{16}+\frac{5q^2y}{4}\Big)+\frac{5q^2y}{4}\cdot12J^2$$
With $b=0.678$ rad/ms and $q=-0.2964$ this gives the formula in the statement.
\end{proof}

The values of $M_2$ for the 6 mixtures are given in Table 2, first for the magnetic coupling alone, and then for 3 choices of the indirect coupling, to be explained later, all having $J=35.2$ Hz.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
mixture&I&II&III&IV&V&VI\\
\hline
$\eta=0$, $J=0$&2.57&2.03&1.85&1.65&1.26&0.95\\
\hline
$\eta=0.2$&1.80&1.44&1.32&1.19&0.92&0.68\\
\hline
$\eta=0.26$&1.61&1.29&1.18&1.06&0.83&0.61\\
\hline
$\eta=0.39$&1.23&0.99&0.91&0.82&0.64&0.47\\
\hline
\end{tabular}
\medskip
\caption{Second moments of the 6 mixtures, in ms$^{-2}$.}
\end{table}

We would like to end this section with 2 remarks on the role of polarization, which depends on how the experiment is done. In \cite{pot} one starts with spins polarized along the field, and uses a pulse of small angle. For xenon-129 in spinless xenon the second moment about the center of the line was computed there, the conclusion being as follows:

\begin{proposition}
For $y=0$, longitudinal polarization $p$, and a pulse of small angle, the second moment gets multiplied by $1-xp^2$. In particular, for $p\leq0.1$ it changes by at most $1\%$.
\end{proposition}

\begin{proof}
This is proved in \cite{pot}, by extending a computation from \cite{acj}, \cite{twh}, the idea being as follows. The local field at a site is a sum over the other sites $r$, with coefficients proportional to $D(r)$, of independent variables which are 0 with probability $1-x$, and $\pm1$ with probabilities $x(1\pm p)/2$. Such a variable has mean $xp$ and variance $x-x^2p^2=x(1-xp^2)$, and the same factor appears in the quantum mechanical computation.
\end{proof}

In \cite{mfs}, \cite{sfs} the pulse is of angle 90. Here the spins of xenon-129 are independent, and polarized in the direction $x$, right after the pulse, and the situation is even simpler:

\begin{theorem}
Assume that at $t=0$ the spins are independent, those of xenon-129 being in the state $(1+2pI_i^x)/2$, with $p\neq0$, and those of xenon-131 being in the tracial state. Then
$$\frac{\langle M^x(t)\rangle}{\langle M^x(0)\rangle}=1-\frac{M_2t^2}{2}+O(t^3)$$
with $M_2$ being the second moment from Proposition $2.1$, for any value of $p$.
\end{theorem}

\begin{proof}
We must compute the average of $[H,[H,M^x]]$. For 2 nuclei of xenon-129 the coupling $J$ commutes with $I_i^x+I_j^x$, and what is left is $[H_{ij},I_i^x+I_j^x]=\frac{3i}{2}D_{ij}(I^y_iI^z_j+I^z_iI^y_j)$. When taking the commutator with $H_{ij}$ itself we obtain $\frac{9}{16}D_{ij}^2(I^x_i+I^x_j)$. When taking the commutator with another $H_{ik}$, each of the terms obtained contains a factor $I^y_j$ or $I^z_j$, whose average is 0. For a pair of different nuclei we obtain $q^2(D_{ij}+J_{ij})^2I_i^x(S_j^z)^2$, with average of $(S_j^z)^2$ equal to $5/4$, and the other terms contain again a factor of average 0. Thus the average is $M_2\langle M^x\rangle$, with $M_2$ as in Proposition 2.1. Finally, the average of $[H,M^x]$ vanishes, for the same reason.
\end{proof}

\section{The missing second moment}

For the mixture with 86\% of xenon-129, Theorem 2.3 gives $M_2=2.57$ ms$^{-2}$ with the magnetic coupling alone. The value in \cite{fes} is 2.64 ms$^{-2}$, the difference coming from a slightly bigger gyromagnetic ratio used there, and from neglecting xenon-131. The value found in experiments, reported in \cite{fes}, is 1.6 ms$^{-2}$. Thus, about 38\% of the second moment is missing. This is a serious problem, because the second moment is an exact quantity, with no approximation involved.

It was suggested in \cite{fes} that the Hamiltonian might be incomplete, or that the atoms might move in the quenched samples. Let us first go through the possible explanations. Regarding the motion, we have the following fact, which is well-known in the theory of magnetic resonance, and which is a nice application of harmonic functions:

\begin{proposition}
Assume that the relative position $r$ of $2$ nuclei fluctuates around its mean, with a law which is invariant under rotations, and supported on a ball of radius smaller than the mean distance. Then the average of the magnetic coupling $D(r)$ equals the coupling at the mean position.
\end{proposition}

\begin{proof}
We have $(1-3\cos^2\theta)/|r|^3=-\partial_u^2(1/|r|)$, with the derivatives being in the direction of the field. Since $1/|r|$ is harmonic outside the origin, so is $D$, and the mean value property applies on each sphere around the mean position.
\end{proof}

In other words, fast isotropic vibrations of the atoms, of amplitude smaller than the distance between neighbors, do not change the magnetic coupling at all. With this in hand, we can formulate the following result:

\begin{proposition}
The missing second moment cannot be explained by:
\begin{enumerate}
\item Polarization, which has no effect on $M_2$, after a pulse of angle $90$.

\item An isotropic coupling between the nuclei of xenon-129, of any size.

\item A bigger distance between atoms, unless this distance grows by $8\%$.

\item Fast isotropic vibrations of the atoms, independent of each other, and with the relative position of $2$ atoms staying in a ball as in Proposition $3.1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Here (1) comes from Theorem 2.5, and (2) comes from Theorem 2.3, because $J$ does not matter for the pairs of xenon-129, and its contribution for the other pairs is positive. As for (3), we have $M_2\sim d^{-6}$, and $(2.57/1.6)^{1/6}\simeq1.082$. Such a growth would mean 27\% more volume, while the distance $d=4.40$ \AA\ was checked with X-rays in \cite{sfs}. Finally, (4) comes from Proposition 3.1, because the relative position of 2 atoms vibrating independently and isotropically has a law which is invariant under rotations.
\end{proof}

There are of course things which are not covered by the above, such as anisotropic motion of the atoms, or atoms moving from a site to another. Let us mention too that (4) is about fast motion, where it is the average of the coupling that matters.

Regarding (2), let us mention that a very big isotropic coupling would make the line narrow in its center, with the second moment being hidden in the far wings. This is the exchange narrowing phenomenon. However, the couplings computed in \cite{vhj}, \cite{hcv} are, for a pair of xenon-129 nuclei, of 35-43 Hz, smaller than $b/2\pi=108$ Hz, and we will see in section 4 that the shape of the line is only slightly affected by them.

We are left with the anisotropic coupling. Here the result is as follows, with the experimental value being understood without error bar, because no such error is given in \cite{fes}:

\begin{theorem}
With $J=35.2$ {\rm Hz}, the value $M_2=1.6$ ${\rm ms}^{-2}$ for the mixture {\rm I} corresponds, on the branch $0\leq\eta\leq1$, to $\eta\simeq0.262$, which means
$$\Delta J\simeq85\ {\rm Hz},\qquad\Delta J'\simeq-25\ {\rm Hz}$$
for a pair of nuclei of xenon-129, and for a pair consisting of xenon-129 and xenon-131. Conversely, the value $\Delta J'=-37.5$ {\rm Hz} computed in \cite{hcv} gives $\eta\simeq0.39$ and $M_2\simeq1.23$ ${\rm ms}^{-2}$.
\end{theorem}

\begin{proof}
According to Theorem 2.3 we have $M_2=A(1-\rho+\rho(1-\eta)^2)+C$, with $\rho=12/\Sigma$, with $A=2.5695$, and with $C=0.0012$ being the contribution of $J$. Solving $M_2=1.6$ gives $(1-\eta)^2=0.545$, so $\eta=0.262$ or $\eta=1.738$, and we keep the first solution. Since $\eta=\Delta J/(3b)$, with $b=107.9$ Hz, this gives $\Delta J=85$ Hz, and then $\Delta J'=q\Delta J=-25$ Hz. In the other sense, $\Delta J'=-37.5$ Hz at distance 4.4 \AA\ gives $\Delta J=126$ Hz, then $\eta=0.39$, and Theorem 2.3 applies.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[x=0.19cm,y=1.9cm]
\draw[->] (0,0)--(56,0) node[right] {$-\Delta J'$ (Hz)};
\draw[->] (0,0)--(0,2.9) node[right] {$M_2$ (ms$^{-2}$)};
\draw[magenta,very thick,domain=0:53,samples=60] plot (\x,{2.57*(1-0.83023*(1-(1-\x/95.94)^2))});
\draw[blue,dashed] (0,1.6)--(25.1,1.6)--(25.1,0);
\draw[brown,dashed] (37.5,0)--(37.5,1.23)--(0,1.23);
\node[blue,right] at (0.5,1.72) {\small experiment};
\node[brown,below] at (37.5,-0.16) {\small computed in \cite{hcv}};
\foreach \x in {10,20,30,40,50}{\draw (\x,-0.04)--(\x,0.04) node[below=4pt] {\small \x};}
\foreach \y in {1,2}{\draw (-0.5,\y)--(0.5,\y) node[left=5pt] {\small \y};}
\end{tikzpicture}
\caption{Second moment of the mixture with $x=0.86$, as function of the anisotropy of the indirect coupling between a xenon-129 and a xenon-131 nucleus.}
\end{figure}

Thus, the indirect coupling has the good sign, as to make the second moment smaller, and its size from quantum chemistry is even bigger than needed. The coupling depends strongly on the distance, and the isotropic part, for the same pair, changes in \cite{hcv} from $-18.8$ Hz at 4.2 \AA\ to $-10.4$ Hz at 4.4 \AA\ and to $-5.2$ Hz at 4.6 \AA. Dividing by $q$ we obtain $J=35.2$ Hz at 4.4 \AA\ for xenon-129, and by logarithmic interpolation $J\simeq42$ Hz at 4.34 \AA, and these are the values that we will use. Also, the computation is for 2 isolated atoms, while in the crystal each pair of neighbors has 4 common neighbors. On the experimental side, \cite{fes} does not give an error bar for the second moment, and the values from Table 2 give an idea about the sensitivity, with $\eta=0.2$ giving 1.80 ms$^{-2}$, which is 13\% above 1.6. Thus $\eta=0.26$ must be compared with what comes from other experiments, and this is what we will do, in sections 5, 6 and 7 below.

We should mention too that the anisotropic coupling was already needed in another experiment, with pairs of xenon atoms trapped in a clathrate \cite{bar}. The effective dipolar coupling found there was explained in \cite{jva}, by using an anisotropy computed with relativistic methods. So, the coupling as such is not new, and what seems to be new is its role in the crystal.

Here is a useful consequence of the above, which bounds what can happen:

\begin{proposition}
For a polycrystal with $y=0$, and with any value of $\eta$, the second moment is at least
$$1-\frac{12}{\Sigma}\simeq16.98\%$$
of the one for the magnetic coupling alone. Also, for $0\leq\eta\leq2$ the magnetic value is never exceeded.
\end{proposition}

\begin{proof}
The quantity in Theorem 2.3 is $1-\frac{12}{\Sigma}+\frac{12}{\Sigma}(1-\eta)^2$, which is at least $1-\frac{12}{\Sigma}$, with equality when $\eta=1$, and which is at most 1 precisely when $|1-\eta|\leq1$.
\end{proof}

Finally, here is how the couplings in the crystal could be measured, by using the initial curvature of the decay, for several mixtures, at the same temperature:

\begin{theorem}
At fixed $d,J,\eta$, the second moment of a polycrystal is of the form $M_2=\alpha x+\beta y$, and the numbers $\alpha,\beta$ determine the weakening of the coupling, and the size of $J$, via
$$\alpha=\frac{9b^2}{20}\big(\Sigma-12+12(1-\eta)^2\big),\qquad J^2=\frac{1}{15}\Big(\frac{\beta}{q^2}-\frac{20\alpha}{9}\Big)$$
with the values $(\alpha,\beta)$, in ${\rm ms}^{-2}$, being $(2.99,0.58)$ for the magnetic coupling alone, and $(2.10,0.47)$ for $\eta=0.2$ and $J=35.2$ {\rm Hz}.
\end{theorem}

\begin{proof}
With $\Sigma_\eta=\Sigma-12+12(1-\eta)^2$, the formula found in the proof of Theorem 2.3 gives $\alpha=9b^2\Sigma_\eta/20$ and $\beta=q^2b^2\Sigma_\eta+15q^2J^2$, and by eliminating $\Sigma_\eta$ we obtain the result.
\end{proof}

This test does not assume anything about the shape of the decay at long times. It would distinguish our mechanism from others, since for instance a static broadening of the line would appear as a constant term, independent of $x,y$. The sign of $J$ is not seen by it.

\section{Fourth moments of mixtures}

We discuss now the fourth moment, which measures the shape of the line. For a Gaussian line we have $M_4/M_2^2=3$, and for a rectangular one we have $M_4/M_2^2=9/5$. For crystals with 1 or 2 types of spins the fourth moment was computed in \cite{vvl}, for diluted crystals in \cite{kab}, and for the mixtures of the 2 isotopes of silver, both of spin 1/2, in \cite{rki}, where a sum of a linear and of a quadratic term in the concentration was found. In our setting, the structure of the result is similar, as follows:

\begin{theorem}
The fourth moment of a mixture is a quadratic polynomial in $x,y$,
$$M_4=c_1x+c_2y+c_3x^2+c_4xy+c_5y^2$$
with $c_1,c_2$ coming from pairs of nuclei, and being given by
$$c_1=\frac{81}{256}\sum_rD(r)^4,\qquad c_2=\frac{41q^4}{16}\sum_r(D(r)+J(r))^4$$
and with $c_3,c_4,c_5$ coming from triples of nuclei, at $0,r,s$, distinct, as follows, with $A,B$ standing for xenon-$129$ and xenon-$131$,
$$c_3=\frac{1}{6}\sum_{r,s}T_{AAA}(r,s),\quad c_4=\frac{1}{2}\sum_{r,s}T_{AAB}(r,s),\quad c_5=\frac{1}{2}\sum_{r,s}T_{ABB}(r,s)$$
where each $T$ is a homogeneous polynomial of degree $4$ in the couplings of the triple.
\end{theorem}

\begin{proof}
We have $[H,M^+]=\sum A_{ij}$, with each $A_{ij}$ being a combination of products of 2 spin operators, one at $i$ and one at $j$. By taking once again the commutator with $H$ we obtain operators of 3 types, namely products of 3 spin operators at different sites $i,j,k$, or of 2 spin operators at $i,j$, or a single operator $I_i^+$. Operators with different supports are orthogonal. Those with support $\{i,j,k\}$ come from the couplings between $i,j,k$, and those with support $\{i,j\}$ come from the coupling between $i,j$, because a third site $k$ cannot disappear: if 2 products of operators at $\{i,k\}$ and at $\{j,k\}$ do not commute, their commutator still involves an operator at $k$, of trace 0. As for the operators $I_i^+$, these come with coefficient $\sum_jc_{ij}$, with $c_{ij}$ depending only on the coupling between $i,j$. Taking the square norm gives terms indexed by pairs and by triples.

Now for a finite set $S$ of nuclei let $Q(S)=2tr(|[H_S,[H_S,M_S^+]]|^2)$, and for a triple let $T(S)$ be the difference between $Q(S)$ and the sum of the 3 quantities $Q$ for its pairs. By the above, the numerator of $M_4$ is the sum of $Q$ over pairs, plus the sum of $T$ over triples. We count each pair and triple once, multiply by the probability of its isotopes, and divide by $x$, and this gives the above formulae, with $c_1,c_2$ being half of the sum of $Q_{AA}$, and the sum of $Q_{AB}$. Finally, we have $Q_{AA}=\frac{81}{128}D^4$ and $Q_{AB}=\frac{41}{16}q^4(D+J)^4$, by a computation with $2$ spins.
\end{proof}

The polynomials $T$ have rational coefficients, computed by the program {\tt clusters.py}. As an example, for 3 nuclei of xenon-129 with $J=0$, and with couplings $D_1,D_2,D_3$, we have:
$$T_{AAA}=\frac{189}{128}\big(D_1^2D_2^2+D_1^2D_3^2+D_2^2D_3^2\big)+\frac{27}{64}D_1D_2D_3(D_1+D_2+D_3)$$

All sums above converge, because $D(r)^2$ has a finite sum, and the terms containing all 3 couplings can be estimated by using the Cauchy-Schwarz inequality.

In order to average over the directions of the field we can use the following fact:

\begin{proposition}
Let $f$ be a polynomial function on the sphere, even, of degree at most $8$, and invariant under the symmetries of the cube. Then its mean is
$$\int f=\frac{2}{35}f(1,0,0)+\frac{9}{35}f\Big(\frac{1}{\sqrt3},\frac{1}{\sqrt3},\frac{1}{\sqrt3}\Big)+\frac{24}{35}f(s,t,0)$$
with $s^2=(3+\sqrt3)/6$ and $t^2=(3-\sqrt3)/6$.
\end{proposition}

\begin{proof}
This is the Lebedev rule with 38 points, written by using the symmetry. By linearity it is enough to check it for the averages of the monomials $u_1^{2a}u_2^{2b}u_3^{2c}$ with $a+b+c\leq4$, over the permutations of the coordinates, whose mean on the sphere is $(2a-1)!!(2b-1)!!(2c-1)!!/(2a+2b+2c+1)!!$, and this is a finite verification.
\end{proof}

Here the double factorials are the usual ones from the theory of Gaussian variables, and the verification, for the 11 monomials in question, is done exactly in the program {\tt averages.py}. Since $M_4$ has degree 4 in the couplings, and these have degree 2 in $u$, the above applies, and gives the exact average over the grains of a polycrystal, from 3 directions only. The coefficients, computed in this way by the program {\tt moments.py}, which does the sums over $s$ by Fourier transform, and with all couplings at distance up to 16 included, are in Table 3. For a distance up to 32 the changes are of less than 0.1\%.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|}
\hline
couplings&$c_1$&$c_2$&$c_3$&$c_4$&$c_5$\\
\hline
$\eta=0$, $J=0$&1.112&0.070&19.16&7.78&0.92\\
\hline
$\eta=0$&1.112&0.066&20.69&8.91&1.17\\
\hline
$\eta=0.2$&0.462&0.031&10.65&4.66&0.63\\
\hline
$\eta=0.26$&0.342&0.024&8.58&3.79&0.52\\
\hline
$\eta=0.39$&0.164&0.014&5.25&2.36&0.34\\
\hline
\end{tabular}
\medskip
\caption{The 5 coefficients of the fourth moment, in ms$^{-4}$. In the last 4 rows we have $J=35.2$ Hz.}
\end{table}

We can see that most of the fourth moment comes from triples, so that we are far from the situation where the spins form isolated pairs. Also, by comparing the first 2 rows, the isotropic coupling changes the fourth moment by about 10\%-20\%, and so there is no serious exchange narrowing, as announced in section 3. The ratios $M_4/M_2^2$ are given in Table 4.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
mixture&I&II&III&IV&V&VI\\
\hline
$\eta=0$, $J=0$&2.29&2.33&2.36&2.38&2.47&2.53\\
\hline
$\eta=0$&2.46&2.49&2.50&2.52&2.58&2.67\\
\hline
$\eta=0.2$&2.55&2.56&2.57&2.58&2.62&2.71\\
\hline
$\eta=0.26$&2.58&2.59&2.59&2.60&2.63&2.72\\
\hline
$\eta=0.39$&2.66&2.65&2.65&2.65&2.66&2.75\\
\hline
\end{tabular}
\medskip
\caption{The ratio $M_4/M_2^2$ for the 6 mixtures, with the Gaussian value being 3. In the last 4 rows we have $J=35.2$ Hz.}
\end{table}

Let us record as well what happens when xenon-129 is very diluted. Here the pairs win, and the line is no longer described by its second moment:

\begin{theorem}
For a polycrystal with $y=0$, and for the magnetic coupling alone, we have
$$\frac{M_4}{M_2^2}\simeq\frac{\kappa}{x},\qquad\kappa=\frac{15\,\Sigma'}{7\,\Sigma^2}\simeq0.1244$$
in the limit $x\to0$, with $\Sigma=\sum_r|r|^{-6}$ and $\Sigma'=\sum_r|r|^{-12}$.
\end{theorem}

\begin{proof}
According to Theorem 4.1 we have $M_4=c_1x+c_3x^2$ and $M_2=\alpha x$, which gives the result, with $\kappa=c_1/\alpha^2$. The mean of $(1-3\cos^2\theta)^4$ being $48/35$, we have $c_1=\frac{81}{256}\cdot\frac{48}{35}b^4\Sigma'$. Also $\alpha=\frac{9}{20}b^2\Sigma$, and so $\kappa=\frac{15}{7}\Sigma'/\Sigma^2$, as claimed. Finally, we have $\Sigma'\simeq12.1319$ and $\Sigma\simeq14.4539$.
\end{proof}

As an illustration, at the concentration of 5\% which was used in \cite{pot} the term coming from pairs is 2.5, and the one coming from triples is 2.1, so that the pairs win there, while for the mixtures in Table 1 it is the other way around. This phenomenon is well-known for diluted dipoles \cite{kab}, \cite{dfe}.

\section{Decay curves of mixtures}

We discuss now the decay function $F$ itself. There is no exact formula for it, and the 2 moments that we have do not determine its long time behavior. What can be done is to replace the nuclei by classical vectors, of length $\sqrt{S(S+1)}$, moving according to the equations
$$\dot S_i=B_i\times S_i,\qquad B_i=\frac{\partial H}{\partial S_i}$$
and to compute the correlation function of the total magnetization, for random initial data. This method is known to work well when each spin has many neighbors \cite{efi}, and when there are few neighbors it must be improved, by treating some of the spins as quantum \cite{sta}. Here is a first reason why it works:

\begin{proposition}
The classical decay function has the same second moment $M_2$ as the quantum one, for any mixture, and for any couplings.
\end{proposition}

\begin{proof}
In the classical setting we have $M_2=\langle|\dot M^+|^2\rangle/\langle|M^+|^2\rangle$, and $\dot M^+$ is a sum over the pairs of spins, with the same coefficients as in the proof of Proposition 2.1, because the Poisson brackets and the commutators of spins are given by the same formulae. What is left are averages of type $\langle(S^z)^2\rangle$, which are equal to $S(S+1)/3$ in both cases.
\end{proof}

For the fourth moment there is a difference, because averages of type $\langle(S^z)^4\rangle$ are not the same in the classical and in the quantum case. This difference can be computed exactly:

\begin{theorem}
For any mixture, any couplings, and any direction of the field, the difference between the classical and the quantum fourth moment is
$$M_4^{class}-M_4=\frac{81x}{640}\sum_r\big(D(r)^4+4D(r)^2J(r)^2\big)+\frac{q^4y}{4}\sum_r(D(r)+J(r))^4$$
so that the fourth moment is always bigger in the classical case.
\end{theorem}

\begin{proof}
We decompose the second derivative of $M^x$ according to the sites involved, as in the proof of Theorem 4.1, which is possible in the classical case too. The terms with 3 sites have degree 1 in each of the 3 spins, and the terms with 1 site are obtained by averaging over the other site an expression which is quadratic in that spin. Thus, in both cases, only the second moments of the spins are involved, and these are the same. The difference comes therefore from the pairs. For 2 nuclei of xenon-129, a computation by using $\langle X^4\rangle=\frac{9}{80}$, $\langle X^2Y^2\rangle=\frac{3}{80}$ on the sphere of radius $\sqrt3/2$ gives for the classical quantity, per nucleus, the value
$$\frac{27D^2}{320}\Big(\frac{21D^2}{4}+6J^2\Big)$$
and subtracting $\frac{81}{256}D^4$ gives the first term. For different nuclei the quantity is $q^4(D+J)^4$ times the average of $(S^z)^4$, with $S=3/2$, which is $\frac{45}{16}$ in the classical case, and $\frac{41}{16}$ in the quantum case.
\end{proof}

As an example, for the mixture I the classical values of $M_4/M_2^2$ are 2.35 for the magnetic coupling alone, and 2.64 for $\eta=0.26$, instead of the values 2.29 and 2.58 from Table 4. Thus, the classical approximation is good here. For the mixture VI we have 2.67 instead of 2.53, and 2.87 instead of 2.72, which shows that the approximation is worse for diluted mixtures.

With the programs {\tt decay.py} and {\tt mixtures.py} we have computed the decay, for a cubic box with 256 sites and periodic boundary, with the isotopes and the direction of the field being random, and with 30000-60000 initial data for each mixture. As a test, by looking at the beginning of the curves for the mixture I, namely at the times up to 0.3 ms, and fitting with a polynomial in $t^2$ of degree 2, we obtain $M_2=2.53$ and $M_4/M_2^2=2.25$ for the magnetic coupling alone, and $M_2=1.57$ and $M_4/M_2^2=2.54$ for $\eta=0.26$. The exact classical values are 2.57, 2.35, and 1.61, 2.64. The agreement is good, with the ratio depending on the times used, and going up to 2.32 in the first case, when using the times up to 0.18 ms.

\begin{figure}[h]
\begin{tikzpicture}[x=2.3cm,y=4.2cm]
\draw[->] (0,0)--(5.1,0) node[right] {$t$ (ms)};
\draw[->] (0,-0.15)--(0,1.12) node[right] {$F(t)$};
\draw[magenta,very thick] plot[smooth] coordinates {(0.00,1.0000) (0.18,0.9597) (0.36,0.8463) (0.54,0.6801) (0.72,0.4890) (0.90,0.3014) (1.08,0.1406) (1.26,0.0209) (1.44,-0.0535) (1.62,-0.0866) (1.80,-0.0879) (1.98,-0.0694) (2.16,-0.0425) (2.34,-0.0161) (2.52,0.0043) (2.70,0.0165) (2.88,0.0208) (3.06,0.0190) (3.24,0.0137) (3.42,0.0072) (3.60,0.0012) (3.78,-0.0031) (3.96,-0.0055) (4.14,-0.0062) (4.32,-0.0057) (4.50,-0.0045) (4.68,-0.0031) (4.86,-0.0019)};
\draw[blue,thick] plot[smooth] coordinates {(0.00,1.0000) (0.18,0.9717) (0.36,0.8907) (0.54,0.7685) (0.72,0.6213) (0.90,0.4665) (1.08,0.3199) (1.26,0.1932) (1.44,0.0933) (1.62,0.0222) (1.80,-0.0219) (1.98,-0.0435) (2.16,-0.0484) (2.34,-0.0425) (2.52,-0.0312) (2.70,-0.0184) (2.88,-0.0070) (3.06,0.0017) (3.24,0.0071) (3.42,0.0094) (3.60,0.0095) (3.78,0.0080) (3.96,0.0058) (4.14,0.0035) (4.32,0.0015) (4.50,0.0001) (4.68,-0.0007) (4.86,-0.0008)};
\draw[brown,thick,dashed] plot[smooth] coordinates {(0.00,1.0000) (0.18,0.9807) (0.36,0.9248) (0.54,0.8379) (0.72,0.7284) (0.90,0.6060) (1.08,0.4804) (1.26,0.3603) (1.44,0.2524) (1.62,0.1610) (1.80,0.0883) (1.98,0.0344) (2.16,-0.0022) (2.34,-0.0239) (2.52,-0.0339) (2.70,-0.0353) (2.88,-0.0311) (3.06,-0.0237) (3.24,-0.0153) (3.42,-0.0072) (3.60,-0.0004) (3.78,0.0048) (3.96,0.0083) (4.14,0.0101) (4.32,0.0105) (4.50,0.0100) (4.68,0.0089) (4.86,0.0073)};
\foreach \x in {1,2,3,4,5}{\draw (\x,-0.015)--(\x,0.015);\node[below] at (\x,-0.1) {\small \x};}
\node[magenta,right] at (2.6,0.9) {\small magnetic coupling alone};
\node[blue,right] at (2.6,0.77) {\small with indirect coupling, $\eta=0.2$};
\node[brown,right] at (2.6,0.64) {\small with indirect coupling, $\eta=0.39$};
\end{tikzpicture}
\caption{The computed decay for the mixture I.}
\end{figure}

We have fitted the curves with $Ae^{-\gamma t}\cos(\omega t+\varphi)$, for $t$ between 2 and 5 ms, with the program {\tt fit.py}. The results for $\omega$ are in Table 5, the errors being statistical. In order to separate the roles of $J$ and of $\eta$, we have included the case where $\eta=0$, and only $J$ is present.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
&measured&$\eta=0$, $J=0$&$\eta=0$&$\eta=0.2$&$\eta=0.26$&$\eta=0.39$\\
\hline
I&$2.06\pm0.04$&$2.64\pm0.09$&$2.44\pm0.19$&$2.24\pm0.16$&$2.12\pm0.08$&$2.13\pm0.03$\\
\hline
II&$1.95\pm0.14$&$2.37\pm0.10$&$2.44\pm0.14$&$2.12\pm0.05$&$2.01\pm0.04$&$1.76\pm0.13$\\
\hline
III&$1.96\pm0.05$&$2.30\pm0.13$&$1.78\pm0.17$&$2.16\pm0.05$&$2.15\pm0.03$&$1.94\pm0.09$\\
\hline
IV&$1.71\pm0.10$&$2.25\pm0.07$&$2.25\pm0.12$&$1.90\pm0.06$&$1.88\pm0.10$&$1.66\pm0.10$\\
\hline
V&$1.74\pm0.05$&$1.94\pm0.05$&$2.02\pm0.09$&$1.82\pm0.10$&$1.57\pm0.08$&$1.24\pm0.03$\\
\hline
VI&$1.53\pm0.05$&$1.98\pm0.07$&$2.12\pm0.11$&$1.38\pm0.04$&$1.16\pm0.03$&$0.89\pm0.01$\\
\hline
\end{tabular}
\medskip
\caption{The frequency $\omega$, in rad/ms, measured in \cite{sfs}, and computed with classical spins. In the last 4 columns we have $J=35.2$ Hz.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[x=1.75cm,y=2.1cm]
\draw[->] (0.4,0.7)--(6.9,0.7);
\draw[->] (0.4,0.7)--(0.4,2.95) node[right] {$\omega$ (rad/ms)};
\foreach \y in {1,1.5,2,2.5}{\draw (0.36,\y)--(0.44,\y) node[left=5pt] {\small \y};}
\foreach \x/\l in {1/I,2/II,3/III,4/IV,5/V,6/VI}{\node[below] at (\x,0.66) {\small \l};}
\draw[black] (0.85,2.02)--(0.85,2.10);\fill[black] (0.85,2.06) circle (2pt);
\draw[magenta] (1.00,2.55)--(1.00,2.73);\fill[magenta] (1.00,2.64) circle (2pt);
\draw[blue] (1.15,2.08)--(1.15,2.40);\fill[blue] (1.15,2.24) circle (2pt);
\draw[black] (1.85,1.81)--(1.85,2.09);\fill[black] (1.85,1.95) circle (2pt);
\draw[magenta] (2.00,2.27)--(2.00,2.46);\fill[magenta] (2.00,2.37) circle (2pt);
\draw[blue] (2.15,2.07)--(2.15,2.16);\fill[blue] (2.15,2.12) circle (2pt);
\draw[black] (2.85,1.91)--(2.85,2.01);\fill[black] (2.85,1.96) circle (2pt);
\draw[magenta] (3.00,2.17)--(3.00,2.42);\fill[magenta] (3.00,2.30) circle (2pt);
\draw[blue] (3.15,2.11)--(3.15,2.20);\fill[blue] (3.15,2.16) circle (2pt);
\draw[black] (3.85,1.61)--(3.85,1.81);\fill[black] (3.85,1.71) circle (2pt);
\draw[magenta] (4.00,2.18)--(4.00,2.33);\fill[magenta] (4.00,2.25) circle (2pt);
\draw[blue] (4.15,1.84)--(4.15,1.96);\fill[blue] (4.15,1.90) circle (2pt);
\draw[black] (4.85,1.69)--(4.85,1.79);\fill[black] (4.85,1.74) circle (2pt);
\draw[magenta] (5.00,1.89)--(5.00,1.99);\fill[magenta] (5.00,1.94) circle (2pt);
\draw[blue] (5.15,1.72)--(5.15,1.92);\fill[blue] (5.15,1.82) circle (2pt);
\draw[black] (5.85,1.48)--(5.85,1.58);\fill[black] (5.85,1.53) circle (2pt);
\draw[magenta] (6.00,1.91)--(6.00,2.04);\fill[magenta] (6.00,1.98) circle (2pt);
\draw[blue] (6.15,1.34)--(6.15,1.43);\fill[blue] (6.15,1.38) circle (2pt);
\draw[brown] (6.3,1.41)--(6.3,1.57);\fill[brown] (6.3,1.49) circle (2pt);
\node[right] at (4.3,2.85) {\small measured in \cite{sfs}};\fill (4.2,2.85) circle (2pt);
\node[right] at (4.3,2.65) {\small magnetic coupling alone};\fill[magenta] (4.2,2.65) circle (2pt);
\node[right] at (4.3,2.45) {\small with indirect coupling, $\eta=0.2$};\fill[blue] (4.2,2.45) circle (2pt);
\end{tikzpicture}
\caption{Measured and computed frequencies, for the 6 mixtures. The brown point for the mixture VI includes the extrapolated quantum correction.}
\end{figure}

For the mixture I, the magnetic coupling alone gives a frequency which is too big, in agreement with \cite{fes}, where the values 2.66 for the asymptotic frequency, and 2.48 at intermediate times, were found by a different method. The same happens for all the other mixtures, where there was no computation so far, as far as we know. The coupling $J$ alone does not change much here, the quadratic mean of the differences with the measured values being 0.43 rad/ms, instead of 0.44 rad/ms for the magnetic coupling alone. With $\eta=0.2$ the frequencies go down, closer to the measured values, in all 6 cases, and the quadratic mean becomes 0.16 rad/ms.

The fits depend on the interval of times, and the decay constant $\gamma$ must be looked at too. In Table 6 we have the quadratic means, over the 6 mixtures, of the differences with the measured values, for 4 intervals. For the frequencies, the indirect coupling with $\eta=0.2$ is better than the magnetic coupling alone in all cases, and the improvement is big at late times. For $\gamma$ there is no such improvement, and at late times the magnetic coupling alone is closer to the measured values. Thus, we have here a test for the frequencies, and not for the whole decay. The curves are not yet in their final regime, as observed in \cite{fes}, and the times used in the experiment are given in \cite{sfs} only for the mixture I, where the fit starts at 2.5 ms.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|}
\hline
times (ms)&$\eta=0$, $J=0$&$\eta=0$&$\eta=0.2$&$\eta=0.26$&$\eta=0.39$\\
\hline
1.2-4.0&0.38, 0.20&0.41, 0.37&0.29, 0.21&0.36, 0.19&0.59, 0.23\\
\hline
1.6-4.5&0.39, 0.21&0.39, 0.45&0.26, 0.17&0.30, 0.13&0.44, 0.15\\
\hline
2.0-5.0&0.44, 0.17&0.43, 0.54&0.16, 0.31&0.20, 0.37&0.34, 0.24\\
\hline
2.5-5.0&0.46, 0.17&0.76, 0.43&0.10, 0.36&0.17, 0.45&0.32, 0.40\\
\hline
\end{tabular}
\medskip
\caption{Mean errors for the 6 mixtures, for $\omega$ in rad/ms, and for $\gamma$ in ms$^{-1}$, with $J=35.2$ Hz in the last 4 columns.}
\end{table}

For the most diluted mixture VI the indirect coupling seems to correct too much. In this mixture a nucleus of xenon-129 has only about 3 neighbors of its own kind, and the classical method is not reliable in such a situation \cite{efi}, \cite{sta}. We have therefore done a quantum computation, with the program {\tt diluted.py}. We take a box with 48 sites and periodic boundary, where the nuclei of xenon-129, about 13 of them, and at most 17, are treated as quantum spins. The trace is replaced by the average over a random vector, and the evolution is computed with a Taylor expansion of order 6. The nuclei of xenon-131 enter via random static values of $S^z$, without exchange between them. We do the classical computation too, in the same boxes, with the same approximations, and we compare the results, for about 270 random boxes. The outcome, for $\eta=0.2$, is in Table 7.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$t$ (ms)&0.9&1.8&2.4&3.0&3.6&4.2&4.8\\
\hline
quantum&0.788&0.367&0.144&0.019&$-0.026$&$-0.027$&$-0.016$\\
\hline
classical&0.790&0.380&0.167&0.045&$-0.004$&$-0.014$&$-0.010$\\
\hline
\end{tabular}
\medskip
\caption{Quantum and classical decay for the mixture VI, in the same small boxes, with $\eta=0.2$ and $J=35.2$ Hz.}
\end{table}

We can see that the 2 curves agree at the beginning, and that later the oscillation is more pronounced in the quantum case. In terms of frequencies, the quantum one is bigger by a factor $1.08\pm0.05$. Regarding the decay constant, this is smaller in the quantum case, by a factor $0.86\pm0.04$, which goes in the good direction too. Halving the time step has no effect on these results, but the size of the box matters, because with 32 sites the factor for the frequencies is $1.23\pm0.05$, so that it decreases with the size. If we multiply the classical value $1.38$ from Table 5 by this factor we obtain $\omega=1.49\pm0.08$ rad/ms, close to the measured value $1.53\pm0.05$ rad/ms. This is of course an extrapolation, from small boxes to big ones, and the true correction might be smaller. For the magnetic coupling alone the factor is $1.02\pm0.06$, and the same procedure gives $2.02\pm0.14$ rad/ms, which is too big. For the mixture V, with $\eta=0.2$, the factor is $1.09\pm0.13$, so that the quantum corrections are not resolved there by our computation.

As a control, we have used the same program {\tt decay.py} for the spins of fluorine in CaF$_2$, which form a simple cubic lattice, and where there is no doubt about the couplings. For the field along $(1,0,0)$ we obtain $\omega=159\pm5$ rad/ms, compared with 144 measured in \cite{sfs}, and 153 measured in \cite{elo}, and for the field along $(1,1,0)$ we obtain $98\pm2$, compared with 106 and 102. This is satisfactory, but it does not say much about the accuracy for diluted xenon.

Let us end this section with an exact statement about the role of the couplings:

\begin{theorem}
Assume that $y=0$, that the couplings are kept only for the neighbors, and set $b'=b-\Delta J/3$. For a given direction of the field, or for a polycrystal, if $b'\neq0$ then
$$F(t)=\Phi_x\Big(b't,\frac{J}{b'}\Big)$$
with $\Phi_x$ depending only on $x$, and if $b'=0$ then $F(t)=1$.
\end{theorem}

\begin{proof}
For neighbors we have $D(r)=b'(1-3\cos^2\theta)$, and so, when $b'\neq0$, we can write $H=b'K$, with $K$ depending only on $J/b'$ and on the crystal, and the first assertion follows from the definition of $F$. As for the second assertion, in this case what is left is the isotropic coupling, which commutes with $M^+$.
\end{proof}

Thus, in this approximation and with $J=0$, the frequencies and decay constants, when measured on correspondingly rescaled times, are proportional to $|b'|$. With $\eta=0.2$ this would mean a frequency smaller by 20\%, so $2.64\to2.11$, for the mixture I. The distant nuclei, which are not affected, and the coupling $J$, bring this to the values in Table 5.

\section{Xenon films on copper}

The experiments in \cite{pot} are quite different from those in \cite{sfs}. There, xenon films with about 3000 layers are grown on a copper surface, at 30 K, the isotopes are pure xenon-129 and pure xenon-132, mixed as desired, and the quantity which is measured is the width of the line. This gives a second test for our coupling. We treat the film as a piece of crystal, and here is a useful geometric fact:

\begin{proposition}
For a film grown along the diagonal $(1,1,1)$, with the field in the plane of the film, the second moment does not depend on the direction of the field in the plane, nor on the possible rotations of the grains around the diagonal. Its value is
$$M_2\simeq\frac{9xb^2}{16}\Big(12.299-10.5\big(1-(1-\eta)^2\big)\Big)$$
for xenon-129 mixed with spinless xenon.
\end{proposition}

\begin{proof}
The first assertion follows from Theorem 2.2, and from the fact that the contribution of the neighbors is as well of the form $\alpha'+\beta'K$. In order to compute this contribution we can take $u=(1,-1,0)/\sqrt2$. Here $\cos^2\theta$ takes the value 0 for 2 neighbors, the value 1 for 2 neighbors, and the value $1/4$ for the remaining 8 neighbors, so the sum of the quantities $(1-3\cos^2\theta)^2$ is $2\cdot1+2\cdot4+8\cdot\frac{1}{16}=10.5$, as claimed.
\end{proof}

The width of the line, however, is not a function of the second moment only, and it does depend on the direction in the plane:

\begin{proposition}
For the directions $v=(1,-1,0)/\sqrt2$ and $w=(1,1,-2)/\sqrt6$, both orthogonal to $(1,1,1)$, the sums over the neighbors are
$$\sum(1-3\cos^2\theta)^2=10.5,\ 10.5,\qquad\sum(1-3\cos^2\theta)^4=34.03125,\ 13.03125$$
so the fourth moment depends on the direction of the field in the plane of the film.
\end{proposition}

\begin{proof}
For $v$ the values of $1-3\cos^2\theta$ were found above to be $-2$, twice, then 1, twice, and $1/4$, 8 times. For $w$ we obtain in a similar way 1, twice, then 0, twice, $-5/4$, 4 times, and $3/4$, 4 times. This gives the above sums. Regarding now the fourth moment, the sum of the quantities $D(r)^4$ appears as the coefficient $c_1$ in Theorem 4.1, with the contribution of the other sites being small.
\end{proof}

In fact, for the direction $w$ the pairs of neighbors in the directions $(1,1,0)$ are at the magic angle, and do not interact magnetically at all. According to \cite{pot}, xenon grows on copper along the diagonal, as above, and the shift of the line found there corresponds to a field which is almost in the plane. The orientation of the grains around the diagonal is not known to us, and we average the decay over all directions in the plane.

The width in \cite{pot} is obtained by fitting the power spectrum $|\int F(t)e^{ist}dt|^2$ with a Lorentzian function. There is a dead time of 0.04 ms, at the beginning of the signal, and the signal is multiplied by $e^{-t/10}$, with $t$ in ms. We have computed this quantity in the same way, with the program {\tt films.py}, starting from classical decay curves, at $d=4.34$ \AA, with $J=35.2$ Hz. The results are in Table 8.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|}
\hline
$x$&measured&$\eta=0$, $J=0$&$\eta=0$&$\eta=0.2$&$\eta=0.26$&$\eta=0.39$\\
\hline
1&750&1047&979&774&717&601\\
\hline
0.71&600, 640&832&784&626&583&492\\
\hline
0.23&320&305&293&263&254&233\\
\hline
\end{tabular}
\medskip
\caption{Width of the line for xenon films, in Hz, at small polarization. The measured values are read from Figure 4.6 in \cite{pot}, the two values for $x=0.71$ being from two series of measurements.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[x=0.9cm,y=0.0045cm]
\foreach \c/\m/\a/\b/\e in {0/750/1047/774/601,4/620/832/626/492,8/320/305/263/233}{
\fill[gray!60] (\c,0) rectangle (\c+0.7,\m);\fill[magenta] (\c+0.8,0) rectangle (\c+1.5,\a);\fill[blue!70] (\c+1.6,0) rectangle (\c+2.3,\b);\fill[brown!80] (\c+2.4,0) rectangle (\c+3.1,\e);}
\draw (-0.3,0)--(11.4,0);
\node[below] at (1.55,0) {\small $x=1$};\node[below] at (5.55,0) {\small $x=0.71$};\node[below] at (9.55,0) {\small $x=0.23$};
\fill[gray!60] (7.2,1000) rectangle (7.5,1060);\node[right] at (7.5,1030) {\small measured in \cite{pot}};
\fill[magenta] (7.2,880) rectangle (7.5,940);\node[right] at (7.5,910) {\small magnetic coupling alone};
\fill[blue!70] (7.2,760) rectangle (7.5,820);\node[right] at (7.5,790) {\small $\eta=0.2$};
\fill[brown!80] (7.2,640) rectangle (7.5,700);\node[right] at (7.5,670) {\small $\eta=0.39$};
\end{tikzpicture}
\caption{Width of the line for 3 films, in Hz, with the numbers from Table 8, and with the mean of the 2 measured values for $x=0.71$.}
\end{figure}

The statistical errors are of 2-7 Hz, and smaller than those of the measurements, where the points in \cite{pot} are scattered by tens of Hz at small polarization. For the pure film the magnetic coupling alone gives a line which is too broad, by 40\%, and $J$ alone corrects only a small part of this. The value $\eta=0.26$, which comes from the second moment of a different crystal, in a different laboratory, gives 717 Hz, compared with the measured 750 Hz, and with no parameter being adjusted. The value $\eta=0.2$ gives 774 Hz. By interpolation, the measured widths correspond to $\eta=0.23$ for $x=1$, and to $\eta=0.18$ and $\eta=0.24$ for the 2 series at $x=0.71$.

These numbers depend on the analysis of the signal. When fitting the spectrum only up to 1 kHz from its center, instead of 2 kHz as above, we obtain 813 and 747 Hz, for $x=1$ and $\eta=0.2,0.26$, and the values of $\eta$ become $0.26$, and $0.21,0.26$. The average over the directions matters too: for the magnetic coupling alone, and without dead time, the field in the direction $v$ gives 1036 Hz at $x=1$, and 219 Hz at $x=0.23$, while the averages are 1003 Hz and 273 Hz.

The film with $x=0.23$ is not conclusive. All the computed widths are smaller there than the measured one, with the magnetic coupling alone being the closest to it, and any other source of broadening, such as a slightly inhomogeneous field, would matter more for this film, which has the narrowest line. We have the following fact:

\begin{theorem}
For a film as above, without xenon-131, the ratio between the second moments with and without the indirect coupling does not depend on $x$. A nucleus of xenon-129 has at least one neighbor of its own kind with probability
$$P=1-(1-x)^{12}$$
which equals $0.957$ at $x=0.23$, and which behaves as $12x$, in the limit $x\to0$.
\end{theorem}

\begin{proof}
The first assertion is clear from Proposition 6.1, and the second one is clear too, because the 12 neighbors are occupied independently.
\end{proof}

Thus, at $x=0.23$ most of the nuclei feel the indirect coupling, and yet, when passing from $\eta=0$ to $\eta=0.2$ at fixed $J$, the computed width decreases by 10\%, instead of 21\% at $x=1$. This suggests that for diluted films the neighbors contribute to the wings of the line, and that its center comes from distant nuclei, whose couplings are of order $xb$. This is not a theorem, because in the diluted limit a nucleus having a close partner still has other ones at comparable distances, and because the estimate $0\leq1-F(t)\leq M_2t^2/2$, with $M_2\sim x$, says nothing at the relevant times, $t\sim1/x$. So, let us formulate the problem:

\begin{question}
For xenon-129 in spinless xenon, does $F(s/x)$ converge when $x\to0$, and does the limit depend on the couplings between neighbors?
\end{question}

For the magnetic coupling alone this is the problem of the line shape for diluted dipoles, discussed in \cite{dfe}, and there is no exact answer, as far as we know. In practice, the conclusion is that the concentrated films are those which are good for measuring $\eta$.

\section{Echoes in natural xenon}

We discuss now a third series of experiments, much older, namely those of Warren and Norberg \cite{wno}, from 1967, for natural xenon at 4.2 K, at ordinary polarization, and in a field of 2550 G. At this temperature $d=4.34$ \AA. The results there are in Table 9, in terms of the constant $T$ obtained by fitting with a Gaussian function $e^{-t^2/2T^2}$, along with what we obtain with classical spins, with the program {\tt echoes.py}, for $J=42$ Hz. For the echo the time is the total one, $t=2\tau$, and we fit $\log F$ linearly in $t^2$, down to 15\% of the initial signal.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|}
\hline
&measured&$\eta=0$, $J=0$&$\eta=0.2$&$\eta=0.26$&$\eta=0.39$\\
\hline
free decay&$0.97\pm0.03$&0.96&1.17&1.24&1.42\\
\hline
$180$ echo&$1.5\pm0.1$&1.07&1.36&1.44&1.64\\
\hline
\end{tabular}
\medskip
\caption{The time constants for natural xenon at 4.2 K, in ms, measured in \cite{wno}, and computed, with $J=42$ Hz in the last 3 columns.}
\end{table}

There is a tension here. The free decay agrees with the magnetic coupling alone, and this was the conclusion in \cite{wno}. However, the echo after a pulse of angle $180$, whose height as function of the time measures the coupling between the nuclei of xenon-129, decays much slower than it should. It was noticed in \cite{wno} that the second moment obtained in this way is about half of the theoretical one, namely 0.44 instead of 0.85 ms$^{-2}$, and that the same happens for xenon-131, with 0.011 instead of 0.021 ms$^{-2}$. The explanation proposed there was that the simple theory of the echo is not accurate. Our computation, which is not based on that theory, gives 1.07 ms, and so this explanation does not seem to work.

A natural way out is that the free decay contains a static broadening, which is erased by the pulse of angle $180$, and which has nothing to do with the couplings. Here is the mathematics of it, with $t$ being measured from the last pulse, and with the pulses being ideal, and acting on xenon-129 only:

\begin{proposition}
Assume that the nuclei of xenon-129 have an extra frequency $\delta$, which is constant on each independent region of the sample. Then the signals are as follows, with $G_\tau,G_\tau'$ being the responses for $\delta=0$ after a pulse of angle $90$ at time $\tau$, for an initial direction along the axis of the pulse, respectively for the orthogonal direction, which is read in the orthogonal channel, and with $E_\tau$ being the response after a pulse of angle $180$:
\begin{enumerate}
\item Free decay: $e^{i\delta t}F(t)$.

\item Pulse $90$, orthogonal phases: $e^{i\delta t}(\cos(\delta\tau)G_\tau(t)+i\sin(\delta\tau)G'_\tau(t))$.

\item Pulse $90$, same phases: $e^{i\delta t}(-\sin(\delta\tau)G_\tau(t)+i\cos(\delta\tau)G'_\tau(t))$.

\item Pulse $180$: $e^{i\delta(t-\tau)}E_\tau(t)$, up to a constant phase.
\end{enumerate}
\end{proposition}

\begin{proof}
The operator $\delta\sum_iI^z_i$, with the sum being over the nuclei of xenon-129 in the region, commutes with the line Hamiltonian, so its effect is to rotate the magnetization by $\delta\tau$ before the pulse, and by $\delta t$ after it. By decomposing the magnetization at the time of the pulse along the axis of the pulse, and along the orthogonal direction, we obtain the above formulae.
\end{proof}

When $\delta$ varies from a region to another, independently of the rest, with a Gaussian law of mean $m$ and variance $s^2$, we must average the above quantities. With $\varphi(z)=e^{imz-s^2z^2/2}$ the signal (1) becomes $\varphi(t)F(t)$, and in (2) and (3) we must replace $e^{i\delta t}\cos(\delta\tau)$ and $e^{i\delta t}\sin(\delta\tau)$ by the following functions:
$$C_\tau(t)=\frac{\varphi(t+\tau)+\varphi(t-\tau)}{2},\qquad S_\tau(t)=\frac{\varphi(t+\tau)-\varphi(t-\tau)}{2i}$$

Finally, (4) becomes $\varphi(t-\tau)E_\tau(t)$, and at $t=\tau$ the broadening disappears. What is seen in the photographs are the absolute values of these signals.

The most interesting signal here is the one in (3), due to the following fact:

\begin{proposition}
In the absence of xenon-131, and with $\delta=0$, the signal $(3)$ in Proposition $7.1$ vanishes, for any $\tau,t$, and for any couplings between the nuclei of xenon-129.
\end{proposition}

\begin{proof}
With the pulses being around the $x$ axis, the magnetization after the first pulse is along $y$, and it is invariant under the rotation $R_y$ by $180$ around the $y$ axis. The line Hamiltonian is invariant under $R_y$ too, and so is the state $A$ obtained at time $\tau$. The second pulse $P$ maps $y\to z$, so $PAP^{-1}$ is invariant under $PR_yP^{-1}=R_z$, and this remains true at later times, because $H$ commutes with $R_z$. But the magnetization in the $xy$ plane changes its sign under $R_z$, and so its average vanishes.
\end{proof}

Thus, the signal (3) measures precisely the couplings with xenon-131, for which the above argument does not work, since the pulse does not act on xenon-131, and the static broadening. The couplings with xenon-131 being known, this gives the broadening. It was mentioned in \cite{wno} that this signal is hard to use, because it is very sensitive to the pulse, but fortunately, photographs of all 4 signals were published there.

We have read the 4 photographs, by taking the middle of the trace, and its height above the base line. The results are in the file {\tt signals.json}, and about 70 of the points are shown in Figure 7. We have compared them with the above signals, with one amplitude per photograph being adjusted, and with $m,s$ being the same for all 4. The results, obtained with the programs {\tt traces.py} and {\tt photographs.py}, are in Table 10, with the error being the quadratic mean of the differences, relative to the initial signal.

\begin{table}[h]
\begin{tabular}{|c|c|c|c|c|c|c|c|}
\hline
$\eta$&0, $J=0$&0&0.1&0.2&0.26&0.3&0.39\\
\hline
error, $m=s=0$&0.093&0.088&0.103&0.129&0.149&0.163&0.197\\
\hline
error, best $m,s$&0.046&0.038&0.024&0.022&0.029&0.036&0.051\\
\hline
best $s$ (rad/ms)&0.57&0.56&0.66&0.74&0.78&0.81&0.87\\
\hline
best $|m|$ (rad/ms)&0.34&0.35&0.31&0.26&0.24&0.22&0.18\\
\hline
\end{tabular}
\medskip
\caption{Comparison with the 4 photographs from \cite{wno}, with $J=42$ Hz in the last 6 columns.}
\end{table}

\begin{figure}[h]
\begin{tikzpicture}[scale=0.93]
\begin{scope}[shift={(0.0cm,0.0cm)},x=1.75cm,y=3cm]
\draw[->] (0,0)--(3.5,0) node[below] {\small $t$};\draw[->] (0,0)--(0,1.15);\node[right] at (1.5,1.05) {\small (a) free decay};
\foreach \x in {1,2,3}{\draw (\x,-0.02)--(\x,0.02) node[below=3pt] {\small \x};}
\draw[magenta,thick] plot[smooth] coordinates {(0.00,1.004) (0.18,0.983) (0.36,0.923) (0.54,0.831) (0.72,0.716) (0.90,0.589) (1.08,0.463) (1.26,0.346) (1.44,0.244) (1.62,0.162) (1.80,0.099) (1.98,0.055) (2.16,0.026) (2.34,0.008) (2.52,0.001) (2.70,0.004) (2.88,0.005) (3.06,0.004) (3.24,0.003)};
\draw[blue,very thick] plot[smooth] coordinates {(0.00,1.003) (0.18,0.984) (0.36,0.927) (0.54,0.839) (0.72,0.729) (0.90,0.608) (1.08,0.487) (1.26,0.375) (1.44,0.276) (1.62,0.195) (1.80,0.132) (1.98,0.085) (2.16,0.052) (2.34,0.030) (2.52,0.016) (2.70,0.008) (2.88,0.004) (3.06,0.001) (3.24,0.000)};
\fill (0.16,1.015) circle (1.3pt);\fill (0.30,0.963) circle (1.3pt);\fill (0.44,0.890) circle (1.3pt);\fill (0.57,0.786) circle (1.3pt);\fill (0.71,0.719) circle (1.3pt);\fill (0.85,0.630) circle (1.3pt);\fill (1.01,0.522) circle (1.3pt);\fill (1.15,0.456) circle (1.3pt);\fill (1.28,0.372) circle (1.3pt);\fill (1.44,0.296) circle (1.3pt);\fill (1.58,0.234) circle (1.3pt);\fill (1.73,0.182) circle (1.3pt);\fill (1.86,0.131) circle (1.3pt);\fill (2.00,0.093) circle (1.3pt);
\end{scope}
\begin{scope}[shift={(7.4cm,0.0cm)},x=1.75cm,y=3cm]
\draw[->] (0,0)--(3.5,0) node[below] {\small $t$};\draw[->] (0,0)--(0,1.15);\node[right] at (1.5,1.05) {\small (b) $90-90$, orthogonal};
\foreach \x in {1,2,3}{\draw (\x,-0.02)--(\x,0.02) node[below=3pt] {\small \x};}
\draw[magenta,thick] plot[smooth] coordinates {(0.00,1.004) (0.12,0.995) (0.24,0.967) (0.36,0.923)};\draw[magenta,thick] plot[smooth] coordinates {(0.40,0.900) (0.58,0.935) (0.76,0.932) (0.94,0.890) (1.12,0.814) (1.30,0.714) (1.48,0.599) (1.66,0.480) (1.84,0.366) (2.02,0.265) (2.20,0.181) (2.38,0.116) (2.56,0.068) (2.74,0.035) (2.92,0.015) (3.10,0.004) (3.28,0.002)};
\draw[blue,very thick] plot[smooth] coordinates {(0.00,1.003) (0.12,0.995) (0.24,0.969) (0.36,0.927)};\draw[blue,very thick] plot[smooth] coordinates {(0.40,0.908) (0.58,0.928) (0.76,0.912) (0.94,0.862) (1.12,0.783) (1.30,0.685) (1.48,0.575) (1.66,0.465) (1.84,0.361) (2.02,0.269) (2.20,0.193) (2.38,0.132) (2.56,0.087) (2.74,0.055) (2.92,0.032) (3.10,0.018) (3.28,0.010)};
\fill (0.12,1.000) circle (1.3pt);\fill (0.23,0.968) circle (1.3pt);\fill (0.33,0.937) circle (1.3pt);\fill (0.47,0.904) circle (1.3pt);\fill (0.64,0.921) circle (1.3pt);\fill (0.81,0.886) circle (1.3pt);\fill (0.99,0.801) circle (1.3pt);\fill (1.16,0.737) circle (1.3pt);\fill (1.33,0.632) circle (1.3pt);\fill (1.50,0.545) circle (1.3pt);\fill (1.67,0.444) circle (1.3pt);\fill (1.85,0.369) circle (1.3pt);\fill (2.02,0.277) circle (1.3pt);\fill (2.19,0.217) circle (1.3pt);\fill (2.36,0.156) circle (1.3pt);\fill (2.53,0.116) circle (1.3pt);\fill (2.70,0.079) circle (1.3pt);\fill (2.87,0.047) circle (1.3pt);
\end{scope}
\begin{scope}[shift={(0.0cm,-4.6cm)},x=1.75cm,y=3cm]
\draw[->] (0,0)--(3.5,0) node[below] {\small $t$};\draw[->] (0,0)--(0,1.15);\node[right] at (1.5,1.05) {\small (c) $90-90$, in phase};
\foreach \x in {1,2,3}{\draw (\x,-0.02)--(\x,0.02) node[below=3pt] {\small \x};}
\draw[magenta,thick] plot[smooth] coordinates {(0.00,1.004) (0.12,0.995) (0.24,0.967) (0.36,0.923) (0.48,0.865) (0.60,0.794)};\draw[magenta,thick] plot[smooth] coordinates {(0.63,0.166) (0.81,0.183) (0.99,0.203) (1.17,0.222) (1.35,0.235) (1.53,0.238) (1.71,0.230) (1.89,0.211) (2.07,0.184) (2.25,0.153) (2.43,0.119) (2.61,0.088) (2.79,0.061) (2.97,0.039) (3.15,0.023) (3.33,0.012)};
\draw[blue,very thick] plot[smooth] coordinates {(0.00,1.003) (0.12,0.995) (0.24,0.969) (0.36,0.927) (0.48,0.871) (0.60,0.804)};\draw[blue,very thick] plot[smooth] coordinates {(0.63,0.131) (0.81,0.149) (0.99,0.183) (1.17,0.219) (1.35,0.248) (1.53,0.262) (1.71,0.261) (1.89,0.245) (2.07,0.218) (2.25,0.184) (2.43,0.148) (2.61,0.113) (2.79,0.082) (2.97,0.056) (3.15,0.037) (3.33,0.023)};
\fill (0.15,1.008) circle (1.3pt);\fill (0.25,0.987) circle (1.3pt);\fill (0.35,0.920) circle (1.3pt);\fill (0.46,0.879) circle (1.3pt);\fill (0.56,0.811) circle (1.3pt);\fill (0.71,0.121) circle (1.3pt);\fill (0.88,0.160) circle (1.3pt);\fill (1.05,0.225) circle (1.3pt);\fill (1.22,0.257) circle (1.3pt);\fill (1.39,0.262) circle (1.3pt);\fill (1.57,0.241) circle (1.3pt);\fill (1.74,0.217) circle (1.3pt);\fill (1.91,0.208) circle (1.3pt);\fill (2.08,0.175) circle (1.3pt);\fill (2.25,0.144) circle (1.3pt);\fill (2.42,0.113) circle (1.3pt);\fill (2.59,0.106) circle (1.3pt);\fill (2.77,0.085) circle (1.3pt);\fill (2.94,0.061) circle (1.3pt);\fill (3.11,0.039) circle (1.3pt);
\end{scope}
\begin{scope}[shift={(7.4cm,-4.6cm)},x=1.75cm,y=3cm]
\draw[->] (0,0)--(3.5,0) node[below] {\small $t$};\draw[->] (0,0)--(0,1.15);\node[right] at (1.5,1.05) {\small (d) $90-180$};
\foreach \x in {1,2,3}{\draw (\x,-0.02)--(\x,0.02) node[below=3pt] {\small \x};}
\draw[magenta,thick] plot[smooth] coordinates {(0.00,1.004) (0.12,0.995) (0.24,0.967) (0.36,0.923) (0.48,0.865) (0.60,0.794)};\draw[magenta,thick] plot[smooth] coordinates {(0.63,0.774) (0.81,0.726) (0.99,0.653) (1.17,0.562) (1.35,0.463) (1.53,0.363) (1.71,0.271) (1.89,0.192) (2.07,0.127) (2.25,0.079) (2.43,0.044) (2.61,0.022) (2.79,0.010) (2.97,0.003) (3.15,0.001) (3.33,0.001)};
\draw[blue,very thick] plot[smooth] coordinates {(0.00,1.003) (0.12,0.995) (0.24,0.969) (0.36,0.927) (0.48,0.871) (0.60,0.804)};\draw[blue,very thick] plot[smooth] coordinates {(0.63,0.784) (0.81,0.776) (0.99,0.738) (1.17,0.675) (1.35,0.595) (1.53,0.504) (1.71,0.410) (1.89,0.321) (2.07,0.242) (2.25,0.175) (2.43,0.122) (2.61,0.081) (2.79,0.052) (2.97,0.032) (3.15,0.019) (3.33,0.010)};
\fill (0.14,0.993) circle (1.3pt);\fill (0.24,0.974) circle (1.3pt);\fill (0.35,0.930) circle (1.3pt);\fill (0.45,0.881) circle (1.3pt);\fill (0.55,0.828) circle (1.3pt);\fill (0.72,0.728) circle (1.3pt);\fill (0.90,0.729) circle (1.3pt);\fill (1.07,0.723) circle (1.3pt);\fill (1.24,0.686) circle (1.3pt);\fill (1.41,0.564) circle (1.3pt);\fill (1.58,0.445) circle (1.3pt);\fill (1.75,0.354) circle (1.3pt);\fill (1.93,0.265) circle (1.3pt);\fill (2.10,0.196) circle (1.3pt);\fill (2.27,0.137) circle (1.3pt);\fill (2.44,0.099) circle (1.3pt);\fill (2.61,0.052) circle (1.3pt);\fill (2.78,0.030) circle (1.3pt);\fill (2.96,0.014) circle (1.3pt);\fill (3.13,0.009) circle (1.3pt);
\end{scope}
\end{tikzpicture}
\caption{The 4 signals, with the time in ms. The dots are read from the photographs in \cite{wno}, the magenta curves are for the magnetic coupling alone, with $s=0.57$ and $|m|=0.34$ rad/ms, and the blue curves are for $\eta=0.2$, with $s=0.74$ and $|m|=0.26$ rad/ms.}
\end{figure}

Without broadening no value of $\eta$ works, the problem being the signal (3), whose height in the photograph is about 0.24, while the couplings alone give at most 0.07. With broadening, a parabola through the 3 lowest points gives the best value $\eta=0.16$. When changing the origin of times by 0.03-0.04 ms, or when allowing for a detector which is nonlinear by 10\%, each time separately, this value moves between 0.13 and 0.19. Also, neglecting the exchange of spins between the nuclei of xenon-131 changes the computed signals by less than 0.001, so that the details of their dynamics do not matter. In Figure 7 both models have their best broadening, and the difference between them is seen in the signal (4), where the magnetic coupling alone decays too fast. As for the echo in Table 9, this gives by interpolation $\eta=0.30\pm0.07$, which is bigger. We do not have a model for the noise, or for the imperfections of the pulses, so that these numbers show a preference, and not a proof.

We should mention that the above interpretation has a price. The broadening $s=0.74$ rad/ms means 118 Hz, or 0.1 G in a field of 2550 G, while in \cite{wno} the inhomogeneity of the field was estimated to be negligible. In other words, the agreement of the free decay with the magnetic coupling alone would be a coincidence, with the broadening compensating the weaker coupling between neighbors. However, the signal (3) is there, and with the couplings considered here it cannot be explained without a broadening.

Let us summarize now our findings. The values of $\eta$ which are suggested by the various experiments, each of them taken separately, are in Table 11. These intervals are not confidence intervals. They come from quantities of different types, and only reflect the choices made in the analysis, as explained above.

\begin{table}[h]
\begin{tabular}{|c|c|c|}
\hline
quantity&experiment&$\eta$\\
\hline
second moment, mixture I&\cite{fes}&0.26\\
\hline
frequencies, 6 mixtures&\cite{sfs}&0.2-0.26\\
\hline
widths, 2 films&\cite{pot}&0.18-0.26\\
\hline
4 photographs, natural xenon&\cite{wno}&0.13-0.19\\
\hline
$180$ echo, natural xenon&\cite{wno}&0.23-0.37\\
\hline
quantum chemistry, 2 atoms&\cite{hcv}&0.39\\
\hline
\end{tabular}
\medskip
\caption{The weakening $\eta$ of the magnetic coupling between neighbors.}
\end{table}

There is some tension in this table, in particular between the 2 lines coming from \cite{wno}. What all the experiments have in common is the sign, and the order of magnitude. In terms of the anisotropy of the indirect coupling, we are led to the following statement:

\begin{theorem}
The value $\eta=0.2$ corresponds to an anisotropy $\Delta J\simeq65$ {\rm Hz} for a pair of neighbors of xenon-129, and $\Delta J'\simeq-19$ {\rm Hz} for a pair of neighbors of xenon-129 and xenon-131, at $d=4.40$ \AA. The corresponding second moment for the mixture {\rm I} is $1.80$ ${\rm ms}^{-2}$, which is $70\%$ of the value for the magnetic coupling alone.
\end{theorem}

\begin{proof}
We have indeed $\Delta J=3b\eta$, and with $b=107.9$ Hz we obtain $\Delta J=64.7$ Hz, and then $q\Delta J=-19.2$ Hz. As for the second moment, this follows from Theorem 2.3.
\end{proof}

\section{Order at nanokelvin temperatures}

We discuss here, as a mathematical continuation of the above, the magnetic order that the nuclei would choose, in zero field, and for $x=1$. The energy scale is $b$, which corresponds to 5 nK, and such temperatures are out of reach for the crystal, but not necessarily for the spins alone, which are well isolated, and can be polarized up to 80\%. The same type of problem appears for copper, also with a face-centered cubic lattice, and with magnetic and isotropic couplings, and was studied in \cite{lwh}, \cite{lin}. The full Hamiltonian, without field, is
$$H=\frac{1}{2}\sum_{i\neq j}\langle S_i,A(r_i-r_j)S_j\rangle,\qquad A(r)=\frac{b_r}{|r|^3}\Big(1-\frac{3rr^t}{|r|^2}\Big)+J_r$$
with $b_r=b(1-\eta),J_r=J$ for the neighbors, and $b_r=b,J_r=0$ for the other ones. We treat the spins as classical vectors of length 1, and for states with wave vector $k$ we look at the matrix $A(k)=\sum_re^{i\langle k,r\rangle}A(r)$, and at its lowest eigenvalue $\lambda(k)$, following \cite{lti}.

For the uniform states the energy depends on the shape of the sample, and we use the most favorable case, that of no demagnetizing field, which is the limit $k\to0$, with spins orthogonal to $k$. Here the result, with the magnetic part being well-known \cite{lti}, \cite{joh}, is as follows:

\begin{proposition}
The lowest eigenvalue for the uniform states, in the limit $k\to0$, is
$$\lambda_0=-\frac{4\pi\sqrt2}{3}b+12J$$
and this quantity does not depend on $\eta$.
\end{proposition}

\begin{proof}
For a cubic lattice with $n$ sites per unit of volume, the matrix of the magnetic coupling in the limit $k\to0$ is $4\pi n(ee^t-1/3)b$, with $e$ being the direction of $k$, and with $n=\sqrt2$ here. The lowest eigenvalue is $-4\pi nb/3$, for spins orthogonal to $k$. Regarding now the neighbors, the sum of the matrices $1-3rr^t$ over the 12 neighbors vanishes, by cubic symmetry, so that $\eta$ plays no role, and the isotropic coupling contributes $12J$.
\end{proof}

The point now is that, for the uniform states, the lowest eigenvalues tell the whole story, even if the corresponding waves are not states with spins of constant length:

\begin{proposition}
The uniform states are ground states precisely when $\lambda(k)\geq\lambda_0$, for any $k$.
\end{proposition}

\begin{proof}
For any state the energy per nucleus is at least $\min_k\lambda(k)/2$, as observed in \cite{lti}, and this gives one implication. Conversely, assume $\lambda(k)<\lambda_0$, and let $v$ be a unit eigenvector, which is real, because $A(k)$ is real and symmetric. We choose a unit vector $w\perp v$, and we look at the following state, whose vectors have length $1$:
$$S_r=\sqrt{1-\varepsilon^2\cos^2\langle k,r\rangle}\,w+\varepsilon\cos\langle k,r\rangle\,v$$
Assume first that $2k$ is not a period. The component in the direction $v$ has energy $\varepsilon^2\lambda(k)/4$ per nucleus. The component in the direction $w$ has mean $1-\varepsilon^2/4+O(\varepsilon^4)$, its other Fourier modes being of order $\varepsilon^2$, so its energy is $\lambda_0(1-\varepsilon^2/2)/2+O(\varepsilon^4)$. Thus, with respect to the uniform state $w$, the energy changes by $\varepsilon^2(\lambda(k)-\lambda_0)/4+O(\varepsilon^3)$, which is negative for $\varepsilon$ small. When $2k$ is a period the argument is the same, with the square of the cosine being now constant, equal to 1.
\end{proof}

Here is a first example, with $k$ at the point $L=\pi(1,1,1)/\sqrt2$. The planes orthogonal to the diagonal $(1,1,1)$ are uniformly magnetized, with the magnetization changing its sign from each plane to the next one:

\begin{proposition}
For the states with alternating planes, with spins in these planes, we have
$$\lambda_L\simeq(-5.1126+6\eta)b$$
and this quantity does not depend on $J$.
\end{proposition}

\begin{proof}
Each site has 6 neighbors in its own plane, and 6 neighbors in the 2 planes nearby, so the isotropic coupling contributes $6J-6J=0$. Regarding the magnetic coupling between neighbors, let $w=(1,1,1)/\sqrt3$. For the 6 neighbors in the plane we have $\langle r,w\rangle=0$, and for the other ones we have $\langle r,w\rangle^2=2/3$, and so the matrix element in the direction $w$ is $6\cdot1-6\cdot(1-2)=12$. Since the matrix is traceless, and invariant under the rotations of order 3 around $w$, the eigenvalue in the plane orthogonal to $w$ is $-6$. The total eigenvalue there, for $\eta=0$, computed by Ewald summation with the program {\tt order.py}, is $-5.1126$, and the factor $1-\eta$ for the neighbors replaces $-6$ by $-6+6\eta$, which gives the result.
\end{proof}

These states beat the uniform ones when $J/b>0.0676+\eta/2$. However, the long waves in the direction $(1,1,0)$ do better, and we have the following result:

\begin{theorem}
The uniform states are not ground states when
$$\frac{J}{b}>c+\frac{5\eta}{8},\qquad c\simeq0.0187$$
which for $\eta=0.2$ means $J>15.5$ {\rm Hz}. In particular, the value $J=35.2$ {\rm Hz} coming from \cite{hcv} excludes the uniform order, for any $0\leq\eta\leq0.39$.
\end{theorem}

\begin{proof}
We take $k=\pi\sqrt2(z,z,0)$, and $v=(1,-1,0)/\sqrt2$, which by symmetry is an eigenvector of $A(k)$. We have to sum over the planes $a+b=m$, in the notation from section 1, on which $\langle k,r\rangle=\pi mz$. With $D_m$ being the sum of the magnetic couplings $-\partial_v^2(1/|r|)$ over such a plane, and with $\xi=\cos(\pi z)$, the gap $g=\langle A(k)v,v\rangle-\lambda_0$ is given by
$$\frac{g}{b}=2\sum_{m\geq1}D_m(\cos(\pi mz)-1)-\eta(4\xi^2+2\xi-6)+\frac{4J}{b}(\xi^2+2\xi-3)$$
because among the neighbors there are 2 with $m=\pm2$, one of each sign, orthogonal to $v$, then 8 with $m=\pm1$, whose magnetic couplings are $1/4$, and 2 with $m=0$. By the Poisson summation formula we have
$$D_m=2\sqrt2\,\pi^2\sum_{(h,l)\neq(0,0)}(-1)^{m(h+l)}\frac{h^2}{H}e^{-\pi mH},\qquad H=\sqrt{h^2+l^2/2}$$
and these numbers decrease exponentially with $m$. In the limit $z\to0$ we obtain
$$\frac{g}{b}=\pi^2z^2\Big(8c+5\eta-\frac{8J}{b}\Big)+O(z^4),\qquad c=-\frac{1}{8}\sum_{m\geq1}m^2D_m\simeq0.018703$$
and the result follows from Proposition 8.2. Finally, we have $b=107.9$ Hz, and for $\eta=0.39$ the bound is $0.262$, while $J=35.2$ Hz means $J/b=0.326$.
\end{proof}

\begin{figure}[h]
\begin{tikzpicture}[x=22cm,y=12cm]
\fill[magenta!15] (0,0)--(0,0.0187)--(0.397,0.2669)--(0.45,0.2801)--(0.45,0)--cycle;
\draw[->] (0,0)--(0.5,0) node[right] {$\eta$};\draw[->] (0,0)--(0,0.43) node[right] {$J/b$};
\draw[magenta,very thick] (0,0.0187)--(0.397,0.2669)--(0.45,0.2801);
\draw[magenta,dashed] (0,0.0676)--(0.45,0.2926);
\draw[brown,dashed] (0,0.326)--(0.45,0.326);\node[brown,above] at (0.08,0.33) {\small value of $J$ from \cite{hcv}};
\fill[blue] (0.2,0.326) circle (2.5pt);\node[blue,above] at (0.2,0.33) {\small $\eta=0.2$};
\fill[blue] (0.39,0.326) circle (2.5pt);\node[blue,above] at (0.39,0.33) {\small 2 atoms};
\node at (0.33,0.08) {\small uniform order};\node at (0.1,0.24) {\small no uniform order};
\foreach \x in {0.1,0.2,0.3,0.4}{\draw (\x,-0.006)--(\x,0.006) node[below=4pt] {\small \x};}
\foreach \y in {0.1,0.2,0.3}{\draw (-0.005,\y)--(0.005,\y) node[left=5pt] {\small \y};}
\end{tikzpicture}
\caption{The region where the uniform states are ground states, for classical spins. The dashed line is where the states with alternating planes become better than the uniform ones.}
\end{figure}

We have searched as well, numerically, over all wave vectors, with {\tt order.py}. For $0\leq\eta\leq0.39$ the above bound turns out to be sharp: when $J/b$ is below it, $\lambda_0$ is the lowest eigenvalue, and so the uniform states are ground states. At bigger values of $\eta$ other directions win, as shown in Figure 8.

For xenon, with $J/b=0.326$, the lowest eigenvalue is at $k=\pi\sqrt2(z,z,0)$, with $z\simeq0.62$ for $\eta=0.2$, where it equals $-4.03b$. The states with alternating planes have there $\lambda_L=-3.91b$, and since half of the lowest eigenvalue is a lower bound for the energy, these states are within 3\% of the optimum. For $\eta=0.39$ we have a similar situation, with a difference of 4\%. We do not know which is the true ground state. For copper, waves in the same direction $(z,z,0)$ were found in \cite{lwh}, for small isotropic couplings.

We would like to end with some questions. The first one is the main one, and it is for the quantum chemists:

\begin{question}
What is the anisotropic coupling between $2$ neighbors inside the crystal, with the $4$ common neighbors taken into account?
\end{question}

Quantum chemistry gives $\eta=0.39$ for isolated atoms, and most of the experiments discussed here point towards a smaller value, so the environment might matter. The assumption of symmetry around the line joining the 2 nuclei should be checked too.

\begin{question}
Can one measure the signal $(3)$ in Proposition $7.1$, in a good field, for the mixtures used in \cite{sfs}?
\end{question}

In the absence of broadening this signal comes only from xenon-131, so that it gives access to the isotropic coupling $J$ too, and for the mixture I it should almost disappear. This would be a simple test for the ideas in section 7.

\begin{question}
What is the true magnetic order of the nuclei of xenon-129, as quantum spins, and what happens for random mixtures?
\end{question}

Finally, the couplings $J$ and $\Delta J$ might be reduced in the crystal by the same factor, with respect to those for 2 atoms. Here is what happens to the order, in this case:

\begin{theorem}
Assume that $J,\Delta J$ are both multiplied by a factor $f>0$, with respect to some initial values satisfying $24J>5\Delta J>0$. Then the uniform order is excluded when
$$\eta>\eta_0,\qquad\eta_0=\frac{c}{3J/\Delta J-5/8}$$
with $c\simeq0.0187$ as in Theorem $8.4$, and with this quantity being independent of $f$.
\end{theorem}

\begin{proof}
We have $J/b=(3J/\Delta J)\eta$, because $\eta=\Delta J/(3b)$, and the ratio $3J/\Delta J$ is independent of $f$. Thus the criterion in Theorem 8.4 reads $(3J/\Delta J)\eta>c+5\eta/8$, which gives the result.
\end{proof}

With the values from \cite{hcv} we have $3J/\Delta J=0.835$, and so $\eta_0\simeq0.09$. This is below all the values of $\eta$ found in sections 3-7, and so, for the couplings considered in this paper, the nuclei of xenon-129 should not choose the uniform order, and this should remain true if quantum chemistry overestimates both couplings, by the same factor.

\end{document}